\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Line percolation and maximal arcs in finite projective planes}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\FF}{\mathbb F}
\newcommand{\PG}{\mathrm{PG}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Line percolation and maximal arcs]{Line percolation and maximal arcs in finite projective planes}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
In $r$-neighbor line percolation on a projective plane of order $q$, every line with at least $r$ infected points
becomes infected, and this is repeated. Let $M_r$ be the largest size of a set of points that does not infect the whole
plane. Gerbner, Keszegh, M\'esz\'aros, Patk\'os and Vizer proved $M_r\le(q+1)(r-1)$, found equality in two cases that
come from hyperovals, and conjectured equality for all $r\ge q/2+2$. We show that for $2\le r\le q+1$ equality holds if
and only if the plane has a maximal arc of degree $q+2-r$, that is, a nonempty set of points that meets every line in $0$
or $q+2-r$ points. Then $q+2-r$ divides $q$. So the conjecture is false for $r=q$ in every plane of odd order $q\ge5$,
and the smallest case is $q=r=5$, where $M_5=21$ and not $24$. By theorems of Denniston and of Ball, Blokhuis and
Mazzocca, for $2<r\le q$ equality holds in $\mathrm{PG}(2,q)$ exactly if $q$ is even and $q+2-r$ is a power of $2$. For
$r=q$ the number $M_q$ is determined by the smallest sets without tangents, and a bound of Blokhuis, Seress and Wilbrink
shows that in $\mathrm{PG}(2,q)$ with $q$ odd the conjectured value is too large by at least $\sqrt{2q}/4$. The value of
$M_r$ remains open in general if there is no maximal arc.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The process}

Let $\Pi$ be a projective plane of order $q\ge2$. It has $q^2+q+1$ points and the same number of lines. Every line has
$q+1$ points, every point is on $q+1$ lines, any two points are on exactly one common line, and any two lines have exactly
one common point. We fix a whole number $r$ and infect some of the points. In every round, each line with at least $r$
infected points becomes infected, which means that all its points are infected from now on. After finitely many rounds
nothing changes any more. A set $A$ of points \emph{percolates} if all points of $\Pi$ are infected at the end when the
points of $A$, and no others, are infected at the beginning.

This process is called $r$-neighbor line percolation. Balister, Bollob\'as, Lee and Narayanan \cite{BBLN} introduced it
for the points and the axis-parallel lines of a grid, and Gerbner, Keszegh, M\'esz\'aros, Patk\'os and Vizer \cite{GKMPV}
studied it in projective planes. One of their questions is how large a set can be that does not percolate. Let
$M_r(\Pi)$ be the largest number of points of such a set. We assume $2\le r\le q+1$ throughout. For $r=1$ a single point
infects the whole plane, and for $r>q+1$ no line ever becomes infected.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.75]
\begin{scope}
\coordinate (A) at (90:2);
\coordinate (B) at (210:2);
\coordinate (C) at (330:2);
\coordinate (D) at (30:1);
\coordinate (E) at (150:1);
\coordinate (F) at (270:1);
\coordinate (O) at (0,0);
\draw (A)--(B)--(C)--cycle;
\draw (A)--(F);
\draw (B)--(D);
\draw (C)--(E);
\draw (O) circle (1);
\foreach \p in {D,E,F,O} \draw[fill=white] (\p) circle (0.13);
\foreach \p in {A,B,C} \draw[fill=black] (\p) circle (0.13);
\end{scope}
\begin{scope}[xshift=6.5cm]
\coordinate (A) at (90:2);
\coordinate (B) at (210:2);
\coordinate (C) at (330:2);
\coordinate (D) at (30:1);
\coordinate (E) at (150:1);
\coordinate (F) at (270:1);
\coordinate (O) at (0,0);
\draw (A)--(B)--(C)--cycle;
\draw (A)--(F);
\draw (B)--(D);
\draw (C)--(E);
\draw (O) circle (1);
\foreach \p in {A,D,E,O} \draw[fill=white] (\p) circle (0.13);
\foreach \p in {B,C,F} \draw[fill=black] (\p) circle (0.13);
\end{scope}
\end{tikzpicture}
\caption{The plane of order $2$. Its seven lines are the three sides of the triangle, the three lines through the
center and the circle. Infected points are black.}\label{fig:fano}
\end{figure}

Figure~\ref{fig:fano} shows the plane of order $2$, the Fano plane, with $r=2$. On the left, each side of the triangle has
two infected points and becomes infected in the first round. After that, each line through the center has two infected
points, and the center becomes infected in the second round. So the three points on the left percolate. On the right, the
three points of a line are infected. Every other line has only one infected point, and nothing happens. A set of four
points always has three points that are not on a line, and it percolates as on the left. Therefore $M_2=3$. The four
healthy points on the right have $0$ or $2$ points on every line.

\subsection{What was known}

\begin{theorem}[{\cite[Propositions 12 to 15]{GKMPV}}]\label{thm:known}
Let $\Pi$ be a projective plane of order $q$.
\begin{enumerate}
\item[(a)] We have $q(r-1)+1\le M_r(\Pi)\le(q+1)(r-1)$.
\item[(b)] If $r<q/2+2$, then $M_r(\Pi)=q(r-1)+1$.
\item[(c)] Let $q$ be even. If $r=q/2+2$ and the dual plane of $\Pi$ has a hyperoval, or if $r=q$ and $\Pi$ has a
hyperoval, then $M_r(\Pi)=(q+1)(r-1)$.
\end{enumerate}
\end{theorem}

A \emph{hyperoval} is a set of $q+2$ points that has $0$ or $2$ points on every line. The lower bound in (a) is the number
of points on $r-1$ lines through one point. They do not percolate, because every other line has only $r-1$ of them. In
\cite{GKMPV} it is assumed that $r\ge3$, but the proofs of (a) and (b) are also valid for $r=2$. The authors believed that
the two cases in (c) belong to a more general pattern, but could neither prove nor disprove it.

\begin{conjecture}[{\cite[Conjecture 16]{GKMPV}}]\label{conj}
If $r\ge q/2+2$, then $M_r(\Pi)=(q+1)(r-1)$.
\end{conjecture}

The numbers of the statements are those of the arXiv version. D. Gerbner told us that the conjecture is the same in the journal version.

\subsection{The result}

Let $1\le n\le q$. A \emph{maximal arc} of degree $n$ in $\Pi$ is a nonempty set $B$ of points such that every line has
$0$ or $n$ points of $B$. For example, single points are maximal arcs of degree $1$, hyperovals are maximal arcs of
degree $2$, and the complement of a line is a maximal arc of degree $q$. The name comes from a bound of Barlotti
\cite{Barlotti}: a nonempty set with at most $n$ points on every line has at most $qn-q+n$ points, and the sets with
equality are the maximal arcs of degree $n$.

\begin{theorem}\label{thm:main}
Let $\Pi$ be a projective plane of order $q$, let $2\le r\le q+1$ and $n=q+2-r$. Then $M_r(\Pi)=(q+1)(r-1)$ if and only if
$\Pi$ has a maximal arc of degree $n$. In this case $n$ divides $q$, and the sets with $(q+1)(r-1)$ points that do not
percolate are exactly the complements of the maximal arcs of degree $n$.
\end{theorem}

\begin{corollary}
If $q+2-r$ does not divide $q$, then $M_r(\Pi)<(q+1)(r-1)$ for every projective plane $\Pi$ of order $q$. In particular,
Conjecture~\ref{conj} is false for $r=q$ in every plane of odd order $q\ge5$.
\end{corollary}

The smallest case in which the conjecture fails is $q=r=5$. It asks for $24$ points, but $M_5=21$, see
Proposition~\ref{prop:small}. For $q\le4$ the conjecture is true: it is then about $r=q+1$, where the complement of a
single point does not percolate, and about $q=r=4$, where the plane has hyperovals.

\section{Proof of the theorem}

\begin{lemma}\label{lem:closed}
Let $A$ be a set of points of $\Pi$ and $B$ its complement. If the points of $A$ are infected, then no other point becomes
infected if and only if every line has $0$ or at least $n=q+2-r$ points of $B$. Hence $M_r(\Pi)=q^2+q+1-b_n(\Pi)$, where
$b_n(\Pi)$ is the smallest size of a nonempty set of points that has $0$ or at least $n$ points on every line.
\end{lemma}

\begin{proof}
A line with $i$ points of $B$ has $q+1-i$ points of $A$. It infects a new point if and only if $i\ge1$ and $q+1-i\ge r$,
that is, if $1\le i\le n-1$. This proves the first statement. If $A$ does not percolate, then the set of all points that
are infected at the end contains $A$, is not the whole plane and does not grow any more. So the largest sets that do not
percolate are the complements of the smallest nonempty sets $B$ as in the first statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $B$ be a nonempty set that has $0$ or at least $n$ points on every line, and let $P$ be a point of $B$. The $q+1$ lines
through $P$ have only $P$ in common, and each of them has at least $n-1$ other points of $B$. Hence
\begin{equation}\label{eq:count}
  |B|\ge1+(q+1)(n-1),
\end{equation}
and the complement of $B$ has at most $q^2+q-(q+1)(n-1)=(q+1)(q+1-n)=(q+1)(r-1)$ points. If there is equality in
\eqref{eq:count}, then all lines through $P$ have exactly $n$ points of $B$. This is true for every point $P$ of $B$, so $B$
is a maximal arc of degree $n$. Conversely, if $B$ is a maximal arc of degree $n$, then the same count gives equality in
\eqref{eq:count}. By Lemma~\ref{lem:closed} this proves the first statement of the theorem and the one about the complements.

Now let $B$ be a maximal arc of degree $n$. Its complement has $(q+1)(r-1)>0$ points. Let $Q$ be one of them. Every point of
$B$ is on exactly one line through $Q$, and each of these lines has $0$ or $n$ points of $B$. So $n$ divides
$|B|=1+(q+1)(n-1)=qn-q+n$, and therefore $n$ divides $q$.
\end{proof}

The argument is the usual one for maximal arcs. What seems to be new is only the connection with line percolation.

\section{Consequences}

For $q/2+2\le r\le q+1$ we have $1\le n\le q/2$. By Theorem~\ref{thm:main}, Conjecture~\ref{conj} is true for given $\Pi$
and $r$ if and only if $\Pi$ has a maximal arc of degree $n$. For $n=1$ this is always the case. The cases $n=2$ and $n=q/2$
are those of Theorem~\ref{thm:known}(c), because of a well-known duality \cite[Section~1]{DDM}: if $B$ is a maximal arc of
degree $n$, then a point outside $B$ is on $|B|/n=q+1-q/n$ lines that meet $B$ and on $q/n$ lines that do not, and so the
lines that do not meet $B$ form a maximal arc of degree $q/n$ in the dual plane.

\subsection{The planes over finite fields}

Let $\PG(2,q)$ be the projective plane over the field $\FF_q$ with $q$ elements.

\begin{theorem}\label{thm:arcs}
\begin{enumerate}
\item[(a)] {\normalfont(Denniston \cite{Denniston})} If $q$ is even and $n$ divides $q$, then $\PG(2,q)$ has a maximal arc of
degree $n$.
\item[(b)] {\normalfont(Ball, Blokhuis and Mazzocca \cite{BBM})} If $q$ is odd and $1<n<q$, then $\PG(2,q)$ has no maximal
arc of degree $n$.
\end{enumerate}
\end{theorem}

Denniston's arcs are easy to describe. Let $q$ be even, let $d\in\FF_q$ be such that $f(x,y)=x^2+xy+dy^2$ is $0$ only for
$x=y=0$, and let $H$ be a subgroup of the additive group of $\FF_q$ with $n$ elements. Then the points $(1,x,y)$ with
$f(x,y)\in H$ form a maximal arc of degree $n$. A short proof of (b) is in \cite{BB}.

\begin{corollary}\label{cor:pg}
Let $2\le r\le q+1$. Then $M_r(\PG(2,q))=(q+1)(r-1)$ if and only if $r=2$, or $r=q+1$, or $q$ is even and $q+2-r$ is a power
of $2$.
\end{corollary}

\begin{proof}
For $r=2$ and $r=q+1$ we have $n=q$ and $n=1$. For $1<n<q$ the statement follows from Theorems~\ref{thm:main}
and~\ref{thm:arcs}.
\end{proof}

So for $\PG(2,q)$ with $q$ odd Conjecture~\ref{conj} is true only for $r=q+1$. If $q=2^h$, then it is true for the $h$
numbers $r=q+2-2^m$ with $0\le m<h$, and false for the other $q/2-h$ numbers $r$ with $q/2+2\le r\le q+1$. For even $q$ the
smallest case in which it is false is $q=8$ and $r=7$.

In general the answer depends on the plane and not only on $q$ and $r$. The plane $\PG(2,16)$ has hyperovals, and so
$M_{16}=255$ for this plane. But Penttila, Royle and Simpson \cite{PRS} found that four of the known planes of order $16$
have no hyperovals. For these planes $M_{16}\le254$.

\subsection{The case \texorpdfstring{$r=q$}{r=q}}

For $r=q$ we have $n=2$. The sets in Lemma~\ref{lem:closed} are then the nonempty sets of points that no line meets in
exactly one point. They are called \emph{sets without tangents} or \emph{untouchable sets}. So $M_q(\Pi)=q^2+q+1-u(\Pi)$,
where $u(\Pi)$ is the smallest size of a nonempty set without tangents in $\Pi$. For odd $q$, Blokhuis, Seress and Wilbrink
\cite{BSW} proved that $u(\PG(2,q))\ge q+\frac14\sqrt{2q}+2$, and for $q\ge7$ they found a set without tangents with $2q-2$
points. We quote both results from \cite{Voorde} and from Section 3.2 of the arXiv version of \cite{HN}. Hence
\begin{equation}\label{eq:tangents}
  q^2-q+3\le M_q(\PG(2,q))\le q^2-1-\tfrac14\sqrt{2q}\qquad(q\ge7\text{ odd}).
\end{equation}
The upper bound is also true for $q=3$ and $q=5$. The conjectured value is $q^2-1$, so it is too large by at least
$\frac14\sqrt{2q}$. For $q=3,5,7,9,11$ we have $u(\PG(2,q))=6,10,12,15,18$ \cite{BSW,Voorde}. This gives
$M_q(\PG(2,q))=7,21,45,76,115$, while $q^2-1=8,24,48,80,120$.

\subsection{Planes of small order}

For $q\le8$ all planes of order $q$ are isomorphic to $\PG(2,q)$, see \cite[Section~3.2]{HN}, and there is no plane of
order $6$. Theorem~\ref{thm:known}(b) and Corollary~\ref{cor:pg} give the numbers $M_r$ for these planes, except for the
following four.

\begin{proposition}\label{prop:small}
We have $M_5=21$ for the plane of order $5$, $M_6=36$ and $M_7=45$ for the plane of order $7$, and $M_7=51$ for the plane of
order $8$.
\end{proposition}

\begin{proof}
\emph{Examples.} For the first two numbers the lower bound in Theorem~\ref{thm:known}(a) is enough. For the other two we name
a set $B$ as in Lemma~\ref{lem:closed}. For $q=7$, $n=2$ let $B$ be the set of the $12$ points $(1,x,y)$ with $xy=1$ or
$xy=-1$. A line $y=mx+c$ with $m\ne0$ has as many points of $B$ as the equations $mx^2+cx=1$ and $mx^2+cx=-1$ have solutions
together. Their discriminants are $c^2+4m$ and $c^2-4m$. If one of them is $0$, then the other one is $2c^2=(3c)^2\ne0$, and
there are $3$ solutions. Otherwise the number of solutions is even. All other lines have $0$ or $2$ points of $B$.

For $q=8$, $n=3$ let $T$ be the set of all $x\in\FF_8$ with $x+x^2+x^4=0$, a subgroup of the additive group with $4$ elements.
Let $B$ consist of the $16$ points $(1,x,y)$ with $x,y\in T$ and the $6$ points $(0,1,m)$ with $m\ne0,1$. For $m\ne0,1$ and
every $c$ there are exactly $2$ elements $x\in T$ with $mx+c\in T$, because $x\mapsto x+x^2+x^4$ and
$x\mapsto mx+(mx)^2+(mx)^4$ are linearly independent linear maps from $\FF_8$ to $\FF_2$. So every line through $(0,1,m)$
except the line at infinity has $3$ points of $B$. All other lines have $0$, $4$ or $6$ points of $B$.

\emph{Upper bounds.} Let $B$ be a nonempty set that has $0$ or at least $n$ points on every line, and let
$|B|=1+(q+1)(n-1)+e$. If a line $l$ meets $B$, we call the number of points of $B$ on $l$ minus $n$ the excess of $l$. Let $X$
be the sum of all excesses. The excesses of the lines through a point of $B$ add up to $e$. We see this if we count $B$ on
these lines as in \eqref{eq:count}. Now we add this over all points of $B$. Since a line with positive excess has at least
$n+1$ points of $B$, we get $(n+1)X\le e|B|$, with equality for $e=1$, where no excess is larger than $1$. The numbers of
points of $B$ on the lines through a point outside $B$ add up to $|B|$. So the excesses of these lines add up to a number that
is congruent to $|B|$ modulo $n$, and hence to at least the remainder $s$ of $|B|$ modulo $n$. We add this over all points
outside $B$ and get $(q+1)X-e|B|\ge s(q^2+q+1-|B|)$. Together,
\begin{equation}\label{eq:X}
  \frac{e|B|+s(q^2+q+1-|B|)}{q+1}\le X\le\frac{e|B|}{n+1},\qquad\text{with equality on the right if $e=1$.}
\end{equation}
We have to show that $|B|$ is at least $10$ for $q=5$, $n=2$, at least $12$ for $q=7$, $n=2$, at least $21$ for $q=7$, $n=3$, and
at least $22$ for $q=8$, $n=3$. By Theorem~\ref{thm:main} we have $e>0$, because $n$ does not divide $q$. We write the other
cases as $(q,n,e)$. For $(5,2,1)$, $(7,2,1)$, $(7,3,1)$ and $(7,3,2)$ it follows from \eqref{eq:X} that $X$ is $\frac83$,
$\frac{10}3$, $\frac92$ and $\frac{19}2$, but $X$ is a whole number. For $(5,2,2)$, $(7,2,2)$, $(7,3,3)$ and $(8,3,1)$ the
lower bounds $\frac{20}3$, $\frac{17}2$, $\frac{67}4$ and $14$ are larger than the upper bounds $6$, $\frac{22}3$, $15$ and $5$.

There remains the case $(8,3,2)$ with $|B|=21$. Every point of $B$ is on one line with $5$ points of $B$ or on two lines with
$4$ points of $B$, and its other lines have $3$ points of $B$. Let $k$ be the number of lines with $5$ points. No two of them
have a common point in $B$, so $21-5k$ points of $B$ are on two lines with $4$ points. Hence there are $2(21-5k)/4$ lines with
$4$ points and $(8\cdot5k+7(21-5k))/3=(147+5k)/3$ lines with $3$ points. So $k$ is odd and divisible by $3$, and $k=3$ because
of $5k\le21$. Then there are three lines with $4$ points, and their points in $B$ are among the $21-15=6$ points that are on no
line with $5$ points. But three lines with $4$ points each have at least $4+3+2=9$ points together, a contradiction.
\end{proof}

Table~\ref{tab:small} shows all cases of Conjecture~\ref{conj} for these planes, except $r=q+1$, where always
$M_r=q(q+1)$. If there is no maximal arc, the true value is closer to the lower bound of Theorem~\ref{thm:known}(a) than to the
upper bound, and in two of the four cases it is equal to the lower bound.

\begin{table}[ht]
\centering
\caption{The numbers $M_r$ for $q/2+2\le r\le q$ in the planes of order $q\le8$, between the two bounds of
Theorem~\ref{thm:known}(a). The upper bound is the conjectured value.}\label{tab:small}
\begin{tabular}{cccccc@{\qquad}l}
\toprule
$q$ & $r$ & $n$ & $q(r-1)+1$ & $M_r$ & $(q+1)(r-1)$ & complement of a largest set\\
\midrule
$4$ & $4$ & $2$ & $13$ & $15$ & $15$ & hyperoval\\
$5$ & $5$ & $2$ & $21$ & $21$ & $24$ & two lines without their common point\\
$7$ & $6$ & $3$ & $36$ & $36$ & $40$ & three lines through a point, without this point\\
$7$ & $7$ & $2$ & $43$ & $45$ & $48$ & $12$ points, see the proof of Proposition~\ref{prop:small}\\
$8$ & $6$ & $4$ & $41$ & $45$ & $45$ & maximal arc of degree $4$\\
$8$ & $7$ & $3$ & $49$ & $51$ & $54$ & $22$ points, see the proof of Proposition~\ref{prop:small}\\
$8$ & $8$ & $2$ & $57$ & $63$ & $63$ & hyperoval\\
\bottomrule
\end{tabular}
\end{table}

\section{Programs}

Two Python programs, which need no other packages and run for about ten seconds each, accompany this paper as ancillary files.
No proof uses them. The program \file{verify.py} builds $\PG(2,q)$ from coordinates and runs the infection round by round. It
compares the largest sets that do not percolate with the maximal arcs, for $q=2$ and $q=3$ among all sets and for $q=4$ among
all sets with $M_r$ or $M_r+1$ points. It finds $M_5$ for $q=5$ and $M_7$ for $q=7$ by a complete search, and it checks
Denniston's arcs for $q=4,8,16$ and a largest set for every row of Table~\ref{tab:small}. These sets are in the file
\file{sets.json}. The program \file{second\_check.py} shares no code with the first one. It builds the planes from perfect
difference sets and infects one line at a time. It checks Lemma~\ref{lem:closed} for all sets if $q$ is $2$ or $3$, finds $M_3$
and $M_4$ for $q=4$ and $M_5$ for $q=5$ by going through all candidates for $B$, repeats the arithmetic in the proof of
Proposition~\ref{prop:small}, and checks the sets in \file{sets.json} with determinants.

\section{Open questions}

What is $M_r(\Pi)$ if $q/2+2\le r\le q$ and $\Pi$ has no maximal arc of degree $q+2-r$? Theorems~\ref{thm:known}
and~\ref{thm:main} only give $q(r-1)+1\le M_r(\Pi)\le(q+1)(r-1)-1$. For $r=q$ and odd $q$ this is the question for the smallest
sets without tangents, which has been open for a long time, and the two bounds in \eqref{eq:tangents} are far from each other.
For planes that are not isomorphic to $\PG(2,q)$, Theorem~\ref{thm:main} turns Conjecture~\ref{conj} into the question which
planes have maximal arcs of which degrees. This is not known in general.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}